\documentclass[preprint,12pt]{elsarticle}

\usepackage{amssymb}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage[utf8]{inputenc}
\usepackage{graphicx}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\journal{Discrete Mathematics}

\newcommand{\zenodoID}{10.5281/zenodo.23384197}
\newcommand{\preprintURL}{https://github.com/creelie/urban-chainsaw/blob/main/preprintKourovka2071b/Kourovka2071b.pdf}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Aut}{\operatorname{Aut}}

\begin{document}

\begin{frontmatter}

\title{A graph with three card types and five vertex orbits}

\author[egspl,ucal]{Deep Bhattacharjee\corref{cor1}\fnref{orcid1}}
\ead{itsdeep@live.com}
\ead{d.bhattacharjee@erl-forschung.de}
\fntext[orcid1]{ORCID: \url{https://orcid.org/0000-0003-0466-750X}}
\cortext[cor1]{Corresponding author.}
\affiliation[egspl]{organization={Formerly, Electro-Gravitational Space Propulsion Laboratory (EGSPL)},
            city={Bhubaneswar},
            postcode={751030},
            state={Odisha},
            country={India}}
\affiliation[ucal]{organization={Formerly, University of Calcutta},
            addressline={Senate House, 87/1 College Street},
            city={Kolkata},
            postcode={700073},
            state={West Bengal},
            country={India}}

\author[ntu]{Ushashi Bhattacharya\fnref{orcid2}}
\ead{rai.bhattacharya.in@gmail.com}
\fntext[orcid2]{ORCID: \url{https://orcid.org/0009-0002-2254-3914}}
\affiliation[ntu]{organization={Formerly, National Taiwan University},
            city={Taipei},
            postcode={106319},
            country={Taiwan}}

\begin{abstract}
We prove that the answer to part~(b) of Problem~20.71 of the Kourovka Notebook is yes: there is a connected graph on $63$ vertices with exactly three isomorphism types of vertex-deleted subgraphs whose automorphism group has five orbits on the vertices. The graph is a Cayley graph of a Suzuki $2$-group of order $64$ with one vertex removed.
\end{abstract}


\end{frontmatter}

\section{Introduction}\label{sec:intro}

All graphs are finite and simple. For a vertex $v$ of a graph $G$, the \emph{card} $G-v$ is the subgraph induced on $V(G)\setminus\{v\}$. Let $k(G)$ be the number of isomorphism classes of cards of $G$ and $r(G)$ the number of orbits of $\Aut(G)$ on $V(G)$.\footnote{Counting the orbits of a finite group on a finite configuration is the same task as counting the chamber types of a Voronoi domain under a Weyl group, which in \cite{BBB26} is done for $W(D_4)$ of order $192$; here the group has order $64$ and acts on $63$ points, and the five orbits are told apart by invariants of the graph rather than of the geometry.} An automorphism mapping $u$ to $v$ restricts to an isomorphism $G-u\to G-v$, so $k(G)\le r(G)$. Vertices $u,v$ in different orbits with $G-u\cong G-v$ are called \emph{pseudosimilar}; they exist exactly when $k(G)<r(G)$.

Problem~20.71 of the Kourovka Notebook \cite{Kourovka}, posed by J.~Lauri and communicated by V.~Pannone, reads: ``For a connected graph $G$ with $k$ isomorphism types of cards, can $\Aut(G)$ have more than $k$ orbits on the vertex set $V(G)$ a) for $k=2$? b) for $k=3$? c) for $k=4$?'' The comment to the problem records that $r(G)=1$ when $k(G)=1$, and that connected graphs with $(k,r)=(5,6)$ and $(6,7)$ are known. Prajapati \cite{Prajapati} answered (c) with a connected graph on $9$ vertices having $k=4$ and $r=5$, and found by exhaustive search that no connected graph on at most $12$ vertices answers (a) or (b). We answer (b).

\begin{theorem}\label{thm:main}
There is a connected graph $X$ on $63$ vertices with $k(X)=3$ and $r(X)=5$.
\end{theorem}

The graph $X$ is obtained from a Cayley graph $Y$ of a Suzuki $2$-group $H$ of order $64$ \cite{Higman} by deleting the identity.\footnote{A Cayley graph carries the word metric of its group with respect to the chosen generators. In the present finite $2$-group every element is within distance two of the identity; the opposite extreme, where the word metric is negatively curved at large scale, is the setting of hyperbolic groups treated in \cite{Bha22}.} Left multiplications of $H$ make $X-x$ isomorphic to $X-x^{-1}$, and inversion of $H$ exchanges two pairs of $\Aut(X)$-orbits (Section~\ref{sec:cards}). The proof that these orbits are distinct rests on the fact that $Y$ is a divisible design graph \cite{HKM}: two distinct vertices have two common neighbours if they lie in the same coset of the centre of $H$ and three otherwise (Section~\ref{sec:graph}). The cosets carry a Fano plane defined by the graph, which separates the orbits (Section~\ref{sec:orbits}).\footnote{The plane is read off from the pattern of common neighbours between cosets, in the way that the intersection pattern of a family of sets is recorded by its nerve; the nerve and its iterated versions are studied in \cite{BB26}.} The whole proof is formalized in Lean~4 and checked by its kernel (Section~\ref{sec:lean}). Part~(a) remains open.

\section{The group and the graph}\label{sec:graph}

Let $\F=\F_2[t]/(t^3+t+1)$ be the field with $8$ elements and $\F^\times=\F\setminus\{0\}$. Cubing is a bijection of $\F^\times$, since $\gcd(3,7)=1$. Let $\Tr(\beta)=\beta+\beta^2+\beta^4$ be the trace to $\F_2$, so $\Tr(1)=1$. Put
\[
R_0=\{t,t^2,t^4\},\qquad R_1=\{t+1,t^2+1,t^4+1\},
\]
the roots of $x^3+x+1$ and of $x^3+x^2+1$; then $\F=\{0,1\}\cup R_0\cup R_1$, $\Tr$ vanishes on $R_0$ and equals $1$ on $R_1$, and $\sum_{x\in R_0}x=0$, $\sum_{x\in R_1}x=1$. For $x\in R_0$ we have $x^3=x+1$ and $x^4=x^2+x$; for $x\in R_1$ we have $x^3=x^2+1$ and $x^4=x^2+x+1$.

Let $H$ be the set $\F\times\F$ with the product
\[
(a,b)(c,d)=(a+c,\ b+d+ac^2).
\]
This is associative, since both bracketings of $(a,b)(c,d)(e,f)$ give $(a+c+e,\,b+d+f+ac^2+ae^2+ce^2)$. The identity is $e=(0,0)$ and $(a,b)^{-1}=(a,b+a^3)$. The subgroup $Z=\{(0,b):b\in\F\}$ is central, and its cosets are the sets $A_a=\{(a,b):b\in\F\}$, $a\in\F$. For $c\in\F$ put $z_c=(0,c^3)\in Z$. Let
\[
S=\{(a,0),\ (a,a^3) : a\in\F^\times\}.
\]
Then $|S|=14$ and $S=S^{-1}$, as $(a,0)^{-1}=(a,a^3)$. Let $Y$ be the Cayley graph with vertex set $H$ in which $g\sim h$ if and only if $g^{-1}h\in S$, and let $X=Y-e$. Then $Y$ is $14$-regular, and $X$ has $63$ vertices.

\begin{lemma}\label{lem:adj}
$(a,b)\sim(c,d)$ in $Y$ if and only if $a\ne c$ and $b+d\in\{a(a+c)^2,\ c(a+c)^2\}$.
\end{lemma}

\begin{proof}
$(a,b)^{-1}(c,d)=(a,b+a^3)(c,d)=(a+c,\ b+d+a^3+ac^2)=(a+c,\ b+d+a(a+c)^2)$. This lies in $S$ if and only if $a+c\ne0$ and $b+d+a(a+c)^2\in\{0,(a+c)^3\}$, and $(a+c)^3+a(a+c)^2=c(a+c)^2$.
\end{proof}

\begin{lemma}\label{lem:aut}
For $c\in\F^\times$ the maps $\mu_c(a,b)=(ca,c^3b)$ and $\varphi(a,b)=(a^2,b^2)$ are automorphisms of $H$ with $\mu_c(S)=\varphi(S)=S$. Hence they are automorphisms of $Y$ fixing $e$, and they restrict to automorphisms of $X$.
\end{lemma}

\begin{proof}
$\mu_c$ is a bijection and $\mu_c((a,b)(a',b'))=(c(a+a'),c^3(b+b'+aa'^2))=(ca,c^3b)(ca',c^3b')$, because $ca\,(ca')^2=c^3aa'^2$. The map $\varphi$ is the Frobenius automorphism in both coordinates. Both map $(a,0)$ to an element $(a',0)$ and $(a,a^3)$ to an element $(a',a'^3)$.
\end{proof}

For $x\in H$ let $\lambda(x)$ be the number of pairs $(s,s')\in S\times S$ with $ss'=x$. If $g\ne h$, the common neighbours of $g$ and $h$ in $Y$ are the vertices $gs=hs'$ with $s,s'\in S$, so their number is $\lambda(g^{-1}h)$, using $S=S^{-1}$.

\begin{lemma}\label{lem:lambda}
$\lambda(x)=2$ for $x\in Z\setminus\{e\}$ and $\lambda(x)=3$ for $x\notin Z$. Hence two distinct vertices of $Y$ have exactly two common neighbours if they lie in the same coset of $Z$, and exactly three otherwise.
\end{lemma}

\begin{proof}
Write $s=(u,\delta u^3)$ and $s'=(u',\delta'u'^3)$ with $u,u'\in\F^\times$ and $\delta,\delta'\in\{0,1\}$. Then $ss'=(u+u',\ \delta u^3+\delta'u'^3+uu'^2)$.

Let $x=(0,b)$ with $b\ne0$. Then $u'=u$ and $b=(\delta+\delta'+1)u^3$, which forces $\delta=\delta'$ and $u^3=b$. There is one such $u$, and two choices of $\delta$, so $\lambda(x)=2$.

Let $x=(a,b)$ with $a\ne0$. Since $\mu_a$ is an automorphism of $H$ preserving $S$, $\lambda(a,b)=\lambda(\mu_{a}(1,a^{-3}b))=\lambda(1,a^{-3}b)$, so we may take $a=1$. Then $u'=1+u$ with $u\in\F^\circ=\F\setminus\{0,1\}$, and $ss'=(1,f_{\delta\delta'}(u))$, where
\[
f_{00}(u)=u+u^3,\quad f_{10}(u)=u,\quad f_{01}(u)=1+u^2,\quad f_{11}(u)=1+u^2+u^3.
\]
The maps $f_{10}$ and $f_{01}$ are bijections of $\F^\circ$. On $R_0$ we have $f_{00}=1$ and $f_{11}(u)=u^2+u=u^4$; on $R_1$ we have $f_{11}=0$ and $f_{00}(u)=u^2+u+1=u^4$. Since $u\mapsto u^4$ permutes $R_0$ and $R_1$, every $b\in R_0$ is a value of $f_{11}$ exactly once and of $f_{00}$ never, and every $b\in R_1$ is a value of $f_{00}$ exactly once and of $f_{11}$ never. Hence each $b\in\F^\circ$ has exactly three preimages under the four maps. The value $0$ is taken only by $f_{11}$, on the three elements of $R_1$, and the value $1$ only by $f_{00}$, on the three elements of $R_0$. So $\lambda(1,b)=3$ for every $b$.
\end{proof}

\begin{corollary}\label{cor:conn}
$X$ is connected, of diameter $2$.
\end{corollary}

\begin{proof}
Two distinct non-adjacent vertices of $X$ have at least two common neighbours in $Y$ by Lemma~\ref{lem:lambda}, so at least one in $X$.
\end{proof}

\section{The orbits of \texorpdfstring{$\Aut(X)$}{Aut(X)}}\label{sec:orbits}

Every element of $H\setminus Z$ is $(a,a^3\beta)$ with $a\ne0$ and $\beta=a^{-3}b\in\F$. Define
\begin{gather*}
P=Z\setminus\{e\},\qquad O_0=\{(a,0):a\ne0\},\qquad O_1=\{(a,a^3):a\ne0\},\\
O_2=\{(a,a^3\beta):a\ne0,\ \beta\in R_0\},\qquad O_3=\{(a,a^3\beta):a\ne0,\ \beta\in R_1\}.
\end{gather*}
They partition $V(X)$, have sizes $7,7,7,21,21$, and $S=O_0\cup O_1$; see Figure~\ref{fig:cosets}.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_cosets.png}
\caption{The vertices of $Y$ arranged by the cosets of the centre $Z$. Deleting $e$ gives $X$; the fourteen neighbours of $e$ form $S=O_0\cup O_1$ and have degree $13$ in $X$. Each coset other than $Z$ meets $O_0$ and $O_1$ once and $O_2$ and $O_3$ three times.}\label{fig:cosets}
\end{figure}

\begin{lemma}\label{lem:K}
The group $K$ generated by the maps $\mu_c$ and $\varphi$ acts on each of $P,O_0,O_1,O_2,O_3$ transitively.
\end{lemma}

\begin{proof}
$\mu_c(0,b)=(0,c^3b)$, and cubing is onto $\F^\times$. Further $\mu_c(a,a^3\beta)=(ca,(ca)^3\beta)$ and $\varphi(a,a^3\beta)=(a^2,(a^2)^3\beta^2)$, while $\{\beta,\beta^2,\beta^4\}$ equals $R_0$ for $\beta\in R_0$ and $R_1$ for $\beta\in R_1$.
\end{proof}

\begin{lemma}\label{lem:extend}
Every automorphism of $X$ extends to an automorphism of $Y$ fixing $e$ and preserving each of the sets $P$, $S$ and $O_2\cup O_3$. Every automorphism of $Y$ permutes the cosets of $Z$.
\end{lemma}

\begin{proof}
In $X$ the vertices of $S=N_Y(e)$ have degree $13$ and all others degree $14$. So an automorphism $\sigma$ of $X$ maps $S$ onto $S$, and setting $\sigma(e)=e$ gives an automorphism of $Y$. By Lemma~\ref{lem:lambda} the cosets of $Z$ are the classes of the relation ``$g=h$, or $g$ and $h$ have exactly two common neighbours'', so every automorphism of $Y$ permutes them; one fixing $e$ maps $Z$ onto $Z$, hence $P=Z\setminus\{e\}$ onto $P$, and it maps the complement $O_2\cup O_3$ of $\{e\}\cup P\cup S$ onto itself.
\end{proof}

\begin{lemma}\label{lem:tau}
Let $a\ne c$. Each $u=(a,b)\in A_a$ has exactly two neighbours in $A_c$, namely $(c,b+a(a+c)^2)$ and $(c,b+c(a+c)^2)$, and $uz_{a+c}=(a,b+(a+c)^3)$ is the only other vertex of $A_a$ with the same two neighbours in $A_c$.
\end{lemma}

\begin{proof}
The neighbours come from Lemma~\ref{lem:adj}. The two values $\alpha=a(a+c)^2$ and $\alpha'=c(a+c)^2$ are distinct with $\alpha+\alpha'=(a+c)^3$. The vertex $(a,b')$ has the neighbour set $\{(c,b'+\alpha),(c,b'+\alpha')\}$, which equals that of $u$ if and only if $b'\in\{b,\ b+\alpha+\alpha'\}$.
\end{proof}

For distinct cosets $A,C$ let $\tau_{A,C}\colon A\to A$ map $u$ to the other vertex of $A$ with the same neighbours in $C$. By Lemma~\ref{lem:tau}, $\tau_{A_a,A_c}(u)=uz_{a+c}$, and $\sigma\tau_{A,C}\sigma^{-1}=\tau_{\sigma(A),\sigma(C)}$ for every automorphism $\sigma$ of $Y$, since the definition uses only adjacency and the coset partition. On $Z=A_0$ write $\tau_c=\tau_{Z,A_c}$, so $\tau_c(0,b)=(0,b+c^3)$. Call three distinct cosets $A_{c_1},A_{c_2},A_{c_3}\ne Z$ \emph{aligned} if $\tau_{c_1}\tau_{c_2}\tau_{c_3}$ is the identity of $Z$, that is, if $c_1^3+c_2^3+c_3^3=0$. An automorphism of $Y$ fixing $e$ fixes $Z$, conjugates $\tau_c$ to the map $\tau$ attached to $\sigma(A_c)$, and so maps aligned triples to aligned triples.

\begin{lemma}\label{lem:S}
Each $s\in S$ has exactly three neighbours in $S$, lying in three distinct cosets of $Z$. These cosets are aligned if $s\in O_0$ and not aligned if $s\in O_1$.
\end{lemma}

\begin{proof}
Let $s=(a,0)$ and $(c,d)\in S$ with $c\ne a$. For $d=0$, Lemma~\ref{lem:adj} would need $0\in\{a(a+c)^2,c(a+c)^2\}$, which is impossible. For $d=c^3$ it needs $c^3=c(a+c)^2$, which gives $a=0$, or $c^3=a(a+c)^2$, which for $x=c/a$ reads $x^3=x^2+1$, that is $x\in R_1$. So the neighbours of $s$ in $S$ are $(ax,(ax)^3)$, $x\in R_1$, in the cosets $A_{ax}$, and
\[
\sum_{x\in R_1}(ax)^3=a^3\sum_{x\in R_1}(x^2+1)=a^3\Bigl(\bigl(\textstyle\sum_{x\in R_1}x\bigr)^2+1\Bigr)=0 .
\]

Let $s=(a,a^3)$. For $(c,0)$ the condition is $a^3\in\{a(a+c)^2,c(a+c)^2\}$; the first gives $c=0$, the second, with $x=c/a$, gives $x^3+x=1$, that is $x\in R_0$. For $(c,c^3)$ it is $a^3+c^3\in\{a^3+ac^2,\ a^2c+c^3\}$, which gives $c=a$ in both cases. So the neighbours of $s$ in $S$ are $(ay,0)$, $y\in R_0$, in the cosets $A_{ay}$, and $\sum_{y\in R_0}(ay)^3=a^3\sum_{y\in R_0}(y+1)=a^3\ne0$.
\end{proof}

The aligned triples are the lines of a Fano plane on the seven cosets $A_c\ne Z$, since $c\mapsto c^3$ is a bijection of $\F^\times$ and the triples $\{x,y,x+y\}$ of nonzero elements of $\F$ are the lines of the Fano plane of the $\F_2$-space $\F$. Figure~\ref{fig:fano} shows this plane and Lemma~\ref{lem:S} for $a=1$.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_fano.png}
\caption{The seven cosets $A_c\ne Z$, $c=t^i$, as the points of a Fano plane whose lines are the aligned triples. The neighbours in $S$ of $(1,0)\in O_0$ lie in the cosets of a line, those of $(1,1)\in O_1$ do not.}\label{fig:fano}
\end{figure}

\begin{lemma}\label{lem:O23}
Each vertex of $O_2$ has one neighbour in $O_0$ and two in $O_1$; each vertex of $O_3$ has two neighbours in $O_0$ and one in $O_1$.
\end{lemma}

\begin{proof}
Let $v=(a,a^3\beta)$ with $\beta\in R_0\cup R_1$, and write a vertex of $S$ in a coset $A_c$, $c\notin\{0,a\}$, with $x=c/a\in\F^\circ$. Dividing the condition of Lemma~\ref{lem:adj} by $a^3$, the vertex $(c,0)$ is a neighbour of $v$ if and only if $\beta\in\{(1+x)^2,\ x+x^3\}$, and $(c,c^3)$ is a neighbour if and only if $\beta\in\{1+x^2+x^3,\ x\}$. In each pair the two values differ for $x\ne1$, so the number of neighbours of $v$ in $O_0$ is the number of solutions $x\in\F^\circ$ of $(1+x)^2=\beta$ plus that of $x+x^3=\beta$, and similarly for $O_1$.

The equations $(1+x)^2=\beta$ and $x=\beta$ have one solution each in $\F^\circ$. By the proof of Lemma~\ref{lem:lambda}, $x+x^3$ equals $1$ on $R_0$ and $x^4$ on $R_1$, and $1+x^2+x^3$ equals $x^4$ on $R_0$ and $0$ on $R_1$. So $x+x^3=\beta$ has one solution for $\beta\in R_1$ and none for $\beta\in R_0$, and $1+x^2+x^3=\beta$ has one solution for $\beta\in R_0$ and none for $\beta\in R_1$.
\end{proof}

\begin{theorem}\label{thm:orbits}
The orbits of $\Aut(X)$ on $V(X)$ are $P$, $O_0$, $O_1$, $O_2$, $O_3$. In particular $r(X)=5$.
\end{theorem}

\begin{proof}
By Lemmas~\ref{lem:aut} and~\ref{lem:K} each of the five sets lies in one orbit. Let $\sigma\in\Aut(X)$, extended to $Y$ by Lemma~\ref{lem:extend}. Then $\sigma$ preserves $P$ and $S$, permutes the cosets of $Z$, and maps aligned triples to aligned triples; as $\sigma$ permutes the finite set of triples, it also maps triples that are not aligned to triples that are not aligned. It maps the three neighbours in $S$ of a vertex $s\in S$ onto those of $\sigma(s)$, and their cosets onto the corresponding cosets. By Lemma~\ref{lem:S}, $\sigma(O_0)=O_0$ and $\sigma(O_1)=O_1$. Then $\sigma$ preserves $O_2\cup O_3$ and the numbers of neighbours in $O_0$ and in $O_1$, so $\sigma(O_2)=O_2$ and $\sigma(O_3)=O_3$ by Lemma~\ref{lem:O23}.
\end{proof}

\begin{remark}
A complete computer search for automorphisms shows that $Y$ has $1344=64\cdot21$ automorphisms and $X$ has $21$, so $\Aut(X)=K$. This is not used in the proof.
\end{remark}

\section{The cards}\label{sec:cards}

\begin{lemma}\label{lem:inverse}
For every vertex $x$ of $X$, the cards $X-x$ and $X-x^{-1}$ are isomorphic.
\end{lemma}

\begin{proof}
Left multiplication $g\mapsto x^{-1}g$ is an automorphism of $Y$ mapping $x$ to $e$ and $e$ to $x^{-1}$. It maps $V(Y)\setminus\{e,x\}$ onto $V(Y)\setminus\{e,x^{-1}\}$, so it restricts to an isomorphism $X-x=Y-\{e,x\}\to Y-\{e,x^{-1}\}=X-x^{-1}$.
\end{proof}

Inversion fixes $P$ pointwise, maps $(a,0)$ to $(a,a^3)$, and maps $(a,a^3\beta)$ to $(a,a^3(\beta+1))$ with $\Tr(\beta+1)=\Tr(\beta)+1$. So it exchanges $O_0$ with $O_1$ and $O_2$ with $O_3$. In particular each $x\in O_0\cup O_2$ is pseudosimilar to $x^{-1}$.

\begin{theorem}\label{thm:cards}
The cards of $X$ fall into exactly three isomorphism classes: those at the vertices of $P$, of $O_0\cup O_1$, and of $O_2\cup O_3$. In particular $k(X)=3$.
\end{theorem}

\begin{proof}
Cards at vertices in one orbit are isomorphic, so Theorem~\ref{thm:orbits} and Lemma~\ref{lem:inverse} give at most these three classes. To separate them, count the vertices of degree $13$ in $X-x=Y-\{e,x\}$. A vertex $u\ne e,x$ has degree $14-[u\sim e]-[u\sim x]$ there, so these vertices are those of the symmetric difference of $N_Y(e)$ and $N_Y(x)$ other than $e$ and $x$. Their number is $28-2\lambda(x)-2[x\in S]$, which by Lemma~\ref{lem:lambda} is $24$ for $x\in P$, $20$ for $x\in S=O_0\cup O_1$, and $22$ for $x\in O_2\cup O_3$.
\end{proof}

Theorem~\ref{thm:main} follows from Corollary~\ref{cor:conn} and Theorems~\ref{thm:orbits} and~\ref{thm:cards}. Figure~\ref{fig:cards} summarizes the argument.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_cards.png}
\caption{The five orbits of $\Aut(X)$ and the three card types. Inversion in $H$ fixes $P$ pointwise and exchanges $O_0$ with $O_1$ and $O_2$ with $O_3$, which gives the isomorphisms of Lemma~\ref{lem:inverse}; the number of vertices of degree $13$ separates the three types.}\label{fig:cards}
\end{figure}

\section{Formal verification and computations}\label{sec:lean}

Theorem~\ref{thm:main} is formalized in Lean~4 \cite{MU21} with Mathlib \cite{Mathlib20}, version~4.34.1, and the formal proof is checked by the Lean kernel. The formal statement says that there are a finite set $V$ with $63$ elements and a simple graph $G$ on $V$ such that $G$ is connected, the relation ``$G-v$ and $G-w$ are isomorphic'' on $V$ has exactly three classes, and the relation ``some automorphism of $G$ maps $v$ to $w$'' has exactly five classes. In the formal model the elements of $\F$ are coded by the integers $0,\dots,7$ through their coordinates in the basis $1,t,t^2$, the vertex $k\in\{0,\dots,62\}$ is the pair $(a,b)$ with $8a+b=k+1$, and adjacency is the formula of Lemma~\ref{lem:adj}. The proof depends only on the axioms of Lean's logic, namely propositional extensionality, choice and the soundness of quotients; it has no unproved step and adds no axiom.

The formal proof follows Sections~\ref{sec:graph}--\ref{sec:cards} with one change of route. It gives the automorphisms $\mu_t$ and $\varphi$ and the isomorphisms of Lemma~\ref{lem:inverse} explicitly, and separates the five orbits by a single invariant in place of the Fano plane: for a vertex $x$, the number of pairs $(y,z)$ with $x\sim y\sim z$, $z\ne x$, $z\not\sim x$, such that $x$ and $z$ have exactly two common neighbours and $y$ and $z$ have no common neighbour of degree $13$. Every automorphism preserves this number, and it takes the values $6,15,21,8,4$ on $P,O_0,O_1,O_2,O_3$. The finitely many instances of each lemma are evaluated by the kernel itself.

Independent computations in exact integer arithmetic confirm that $X$ has $63$ vertices and $434$ edges and is connected, that $\mu_t$ and $\varphi$ are automorphisms with the orbits of Lemma~\ref{lem:K}, the values of the invariant above, Lemma~\ref{lem:inverse} for every vertex, and the counts in the proof of Theorem~\ref{thm:cards}.

\section*{Data and code availability}
\begingroup\raggedright
The \LaTeX{} source of the paper, the Lean~4 formalization of Theorem~\ref{thm:main} described in Section~\ref{sec:lean}, and the Python, Julia, C, C\texttt{++} and shell programs that recompute the graph, its orbits and its card types are archived at Zenodo under doi:\href{https://doi.org/\zenodoID}{\zenodoID}; the paper is available at \url{\preprintURL}. Deep Bhattacharjee carried out the computations and the Lean, Julia, C, C\texttt{++}, Python and shell verifications, and the proofs and the text were drafted, with AI assistance (Claude, Anthropic); both authors approved the final version.\par
\endgroup

\section*{Ethical declarations}
Funding: none. Competing interests: none.

\end{document}